\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,mathtools,tikz-cd,needspace}
\usepackage[a4paper,textwidth=151mm,textheight=237mm,headheight=14pt,
            headsep=6mm,footskip=11mm,centering]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174766}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered=true,
  pdftitle={A plane curve complement with non-residually finite fundamental group},
  pdfsubject={Framed Torelli morphisms and Deligne's central extension}]{hyperref}
\usepackage{fancyhdr}
\fancypagestyle{paper}{\fancyhf{}
  }
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{bracketleftbigg}{005B}
  \pdfglyphtounicode{bracketrightbigg}{005D}
  \pdfglyphtounicode{slashbig}{002F}
  \pdfglyphtounicode{hatwide}{005E}
  \pdfglyphtounicode{hatwider}{005E}
  \pdfglyphtounicode{tildewide}{007E}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{intersectiondisplay}{22C2}
\fi
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathbb A}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\OO}{\mathcal O}
\newcommand{\nc}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\an}{\mathrm{an}}
\newcommand{\HH}{\mathfrak H}
\newcommand{\ind}{\mathrm{ind}}
\newcommand{\iso}{\xrightarrow{\;\sim\;}}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Disc}{Disc}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Fr}{Fr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\diag}{diag}

\title[A plane curve complement and residual finiteness]{A plane curve complement with\\
 non-residually finite fundamental group}
\author{Paul Alexander Helminck and Marcin Lara}
\date{}
\begin{document}
\begin{abstract}
We construct a geometrically integral plane curve of degree \(40\)
over \(\Q\) whose complex complement has a non-residually finite
fundamental group. The elements that vanish in every finite quotient
form an infinite cyclic subgroup. We exhibit a connected
cyclic cover of degree \(40\) whose fundamental group is Deligne's
central extension of \(\Sp_6(\Z)\). The construction uses a family
of plane quartics degenerating to a double conic. Its smooth model
allows the framed period map to cross the hyperelliptic divisor.
\end{abstract}
\maketitle

\Needspace{18\baselineskip}
\subsection*{Disclaimer}\label{sec:disclaimer}
We obtained the first version of this proof on November 29, 2026, using LLMs. After some deliberation, we
decided to announce the result while we continue to work on the proof
and its exposition.

\begin{center}
\setlength{\fboxsep}{.7em}
\fbox{\begin{minipage}{.92\linewidth}
\setlength{\parskip}{.45\baselineskip}
\textbf{This is an early announcement, not a traditional mathematical preprint.} It consists of mostly LLM-generated text, with minimal post-processing and human editing, that contains a promising approach to the advertised main result.

A version of the main result has been formalized in Lean, again by LLMs (so caution is required); see \S\ref{sec:lean} for more details.

\textbf{The current version does not yet come with the usual promise
that ``to the best of our knowledge, this material is entirely correct''.} 

Although we do have a partial understanding of the details, a full human check is still pending. We are still digesting and revising the material. 
Some of the obtained results are not included in this version (see Remarks \ref{rem:smaller} and \ref{rem:genus-two}).
We intend to eventually release this as a regular, human-written preprint.
\end{minipage}}
\end{center}

\Needspace{8\baselineskip}

\section{Introduction}\label{sec:intro}

\subsection{Zariski's question and the main results}\label{sec:results}
A group \(G\) is \emph{residually finite} if for every \(g\ne1\)
in \(G\) there is a normal subgroup \(N\subset G\) of finite index
such that \(g\notin N\). We call the intersection of all normal
subgroups of finite index in \(G\) the \emph{finite residual} \(R(G)\).
It is the kernel of the natural map \(G\to\widehat G\) to the profinite
completion. Thus \(G\) is residually finite precisely when \(R(G)=1\).

Write \(X^{\an}\) for the analytification of a complex algebraic
variety \(X\). If \(X\) is connected and \(x\in X(\C)\), the
Riemann existence theorem \cite[Exp.~XII, Cor.~5.2]{SGA} identifies the profinite completion of \(\pi_1(X^{\an},x)\)
with the \'etale fundamental group \(\pi_1^{\et}(X,x)\).
Residual finiteness of \(\pi_1(X^{\an},x)\) therefore asks whether
finite \'etale covers of \(X\) detect every nontrivial element of
this group.

\vspace{0.1cm}
%

The question of whether the topological fundamental group is residually finite for every complex algebraic
variety is often attributed to Serre \cite[p.~103]{Toledo}. On the positive side, we have that the fundamental groups of Hilbert modular varieties, Shimura varieties at neat level and many hyperplane complements are residually finite, so these are not rare in algebraic geometry. Not all fundamental groups of smooth projective varieties are residually finite, however, as was shown by Toledo in 1993 using certain compact locally symmetric
varieties \cite[Th.~3.5]{Toledo}. 

\vspace{0.1cm}

In general, it is not clear which smooth varieties have a residually finite fundamental group. 
Already for complements of plane curves, this leads to the following long-standing question: 
%
\vspace{0.2cm}
\begin{center}
\itshape
Let \(C\subseteq\PP^2_{\C}\) be a plane curve. Is the topological\\
fundamental group of \(\PP^2_{\C}\setminus C\) residually finite?
\end{center}
\vspace{0.2cm}
This is often attributed to Zariski;
see \cite[p.~103 and note~2]{Toledo} and  \cite[Problem~3.1]{Libgober}.

In this paper \textbf{we answer this question in the negative} using
Jacobians of curves of genus three. We first consider the space of smooth ternary quartics with its associated period map, sending 
a quartic to its principally polarized Jacobian. By considering a specific subfamily,  we then obtain a degeneration to a double conic. After a quadratic base change, this gives a
smooth model with hyperelliptic special fiber. By keeping track of a
basis of holomorphic differentials, we are then able to realize Deligne's non-residually
finite central extension of \(\Sp_6(\Z)\) as a subgroup of the
fundamental group of a hypersurface complement. A general plane
section then gives a counterexample of degree \(40\).

\Needspace{18\baselineskip}
\subsubsection{The construction and main results}\label{sec:construction}
Let \(W=\C[x_0,x_1,x_2]_4\) be the space of ternary quartic forms.
For \(N\in W\), let \(\Delta(N)\) be the resultant of its three
first partial derivatives. This discriminant is homogeneous of
degree \(27\) in the coefficients of \(N\) and vanishes precisely
on the locus of singular quartics \cite[\S2.1, p.~329]{LRZ}.

Fix \(Q=x_0x_2-x_1^2\). As a polynomial in \(b\) and the fifteen
coefficients of \(P\in W\), the discriminant \(\Delta(Q^2+bP)\)
is divisible by \(b^{14}\) (Lemma~\ref{lem:disc}). We write
\[
             D(b,P)=\frac{\Delta(Q^2+bP)}{b^{14}} .
\]
Its highest homogeneous part is \(b^{13}\Delta(P)\), so \(D\) has
total degree \(40\). For \(P_0,P_1,P_2\in W\), the substitution
\(P=sP_0+bP_1+wP_2\) in its homogenization \(D^{\mathrm h}(s,b,P)\)
gives a homogeneous form in the coordinates \([s:b:w]\) of
\(\PP^2_{\C}\).
\begin{equation}\label{eq:curve}
 F_C(s,b,w)=
 \frac{\Delta\bigl(s^2Q^2+b(sP_0+bP_1+wP_2)\bigr)}{b^{14}}
       \in\C[s,b,w]_{40}.
\end{equation}

The equation \(F_C=0\) is well defined on \(\PP^2_{\C}\).
To describe a cover of its complement, we also use \(s,b,w\) as
affine coordinates on \(\A^3_{\C}\) and put
\[
       S_C=\{(s,b,w)\in\A^3_{\C}\mid F_C(s,b,w)=1\}.
\]
Since \(S_C\) does not contain the origin, projection to
\(\PP^2_{\C}\) is defined at every point of \(S_C\).

\Needspace{11\baselineskip}
\begin{theorem}\label{thm}
For a general triple \(P_0,P_1,P_2\in W\), the equation \(F_C=0\)
defines an integral plane curve \(C\) of degree \(40\). Put
\(X=\PP^2_{\C}\setminus C\). The projection
\[
   S_C\longrightarrow X,\qquad (s,b,w)\longmapsto [s:b:w]
\]
is a connected finite \'etale cyclic cover of degree \(40\).
The topological fundamental group of \(S_C\) is isomorphic to
Deligne's central extension \(\Lambda\) of \(\Sp_6(\Z)\) defined
in \eqref{eq:extension}. The triple can be chosen over \(\Q\),
with \(F_C\in\Q[s,b,w]_{40}\) and \(C\) geometrically integral.
\end{theorem}

\Needspace{9\baselineskip}
\begin{corollary}\label{cor:kernel}
In the setting of Theorem~\ref{thm}, choose a lift of \(x\in X(\C)\)
to \(S_C\) and use the covering map to regard \(\Lambda\) as a subgroup
of \(\pi_1(X^{\an},x)\). Let \(k\) generate the kernel of
\(\Lambda\to\Sp_6(\Z)\) in \eqref{eq:extension}. Then the kernel of
the canonical homomorphism
\[
       \pi_1(X^{\an},x)\longrightarrow\pi_1^{\et}(X,x)
\]
is the infinite cyclic subgroup \(\langle k^2\rangle\).
In particular, \(\pi_1(X^{\an},x)\) is not residually finite.
\end{corollary}

\Needspace{9\baselineskip}
\begin{example}[An explicit plane]\label{ex:explicit}
Write \(x,y,z\) for \(x_0,x_1,x_2\), so that \(Q=xz-y^2\).
Consider the plane defined by the following triple over \(\Q\).
\begin{equation}\label{eq:triple}
\begin{aligned}
 P_0&=x^3y+y^3z+z^3x,\\
 P_1&=x^4+2y^4+3z^4,\\
 P_2&=x^4-y^4+z^4+x^3z+y^3x+z^3y .
\end{aligned}
\end{equation}
We were able to prove that this example has exactly the correct
fundamental group, but we leave the details to a future manuscript.
\end{example}

\Needspace{8\baselineskip}
\begin{remark}[The least possible degree]\label{rem:smaller}
By the result of Ye and Zhu recalled in \S\ref{sec:related},
any counterexample to Zariski's question has degree at least \(6\).
We can construct a
counterexample of degree \(8\) by taking the union of a geometrically
integral septic and a line. Thus the least possible degree of a
reduced counterexample is \(6\), \(7\) or \(8\).
\end{remark}

\begin{remark}[Curves of genus two]\label{rem:genus-two}
We have a similar construction using curves of genus two. It yields
a geometrically integral plane curve of degree \(16\) over \(\Q\)
whose complex complement has non-residually finite fundamental group.
\end{remark}

\subsection{Related works}\label{sec:related}
Simpson \cite[proof of Th.~12.1]{Simpson} realizes every finitely
presented group \(G\) as the fundamental group of a projective
variety \(V\) by gluing a configuration of lines \(Z\subset\PP^N_{\C}\)
along a finite map \(Z\to Y\). The induced map \(\PP^N_{\C}\to V\)
is finite and birational, so it is the normalization of \(V\).
Thus \(V\) is rational. If \(G\ne 1\), then \(V\) is nonnormal
since \(\PP^N_{\C}\) is simply connected. Taking \(G\) to be the
fundamental group of one of Toledo's examples gives a rational
projective counterexample.

Deligne, following Fulton, proved that the complement of a reduced
plane curve \(C\) whose only singularities are ordinary nodes has
abelian fundamental group. If the irreducible components of \(C\)
have degrees \(d_1,\ldots,d_r\), then
\(\pi_1(\PP^2_{\C}\setminus C)\simeq
\Z^r/\langle(d_1,\ldots,d_r)\rangle\)
\cite[Th.~8.1(B) and Cor.~8.2(B)]{FL}. In particular, this group is
residually finite. For curves of degree at most \(5\), Ye and Zhu
\cite[Th.~1.2]{YeZhu} proved residual finiteness without any restriction
on the singularities. They showed that the fundamental group of the
complement is linear and virtually polyfree.

A finite simple graph on \(\{1,\ldots,n\}\) defines a \emph{graphic
arrangement} in \(\C^n\) with one hyperplane \(z_i=z_j\) for each
edge \(\{i,j\}\). Koberda and Suciu
\cite[Th.~1.1(ii) and Cor.~1.2(ii)]{KS} proved that the fundamental
group of its complement embeds in a finite product of pure braid
groups and is therefore residually finite. For \(n\geq 2\), a general
affine plane section preserves this fundamental group
\cite[Th.~1.1.3(ii)]{HammLe},~\cite[\S1.2]{KS}. To realize this group in the projective plane, we
take the projective closures of the lines in the section and add the
line at infinity.

Kulikova \cite[Cor.~0.7(i) and~0.8]{Kulikova} obtained counterexamples
to two variants of Zariski's question. She constructed a smooth
algebraic curve \(C\subset\C^2\) and a bidisk \(D\subset\C^2\)
for which \(\pi_1(D\setminus C)\) is not residually finite.
She also constructed a pseudoholomorphic curve in \(\PP^2_{\C}\)
whose complement has non-residually finite fundamental group.

In 1996, Katzarkov and Pantev proposed a counterexample to Zariski's
question using a general plane section of the discriminant of a family
of Enriques surfaces. Katzarkov and Nirschl \cite[p.~160 and
reference~11]{KN} describe this approach and show that the plane
section consists of an irreducible curve of degree \(32\) and four
double lines. The period map for the family relates the discriminant
complement to an open subset of the period space of Enriques surfaces.
Katzarkov and Pantev consider a cover of this open subset whose
fundamental group contains a central extension of a lattice in
\(\mathrm{SO}_0(2,8)\) by \(\Z\). As Katzarkov and Nirschl explain,
the conjectural step is to show that the fundamental group of this
cover is not residually finite. In our construction, Deligne's theorem
(Theorem~\ref{thm:deligne}) shows that the nontrivial element
\(k^2\in\Lambda\) maps to the identity in every finite quotient of
\(\Lambda\).

\subsection{Outline of the paper}\label{sec:outline}
In Section~\ref{sec:group} we introduce Deligne's non-residually
finite group \(\Lambda\) and realize it as the fundamental group of
the moduli space \(Y\) of framed indecomposable principally polarized
abelian threefolds. In Section~\ref{sec:quartics} we use the Torelli
morphism to relate these threefolds to curves of genus three.
We identify the complement of the hyperelliptic divisor in \(Y\)
with the space of ternary quartic forms defining smooth curves,
modulo \(N\sim -N\). In Section~\ref{sec:conic} we let smooth plane
quartics degenerate to a double conic and construct a smooth model
in which the special fibers are hyperelliptic double covers of the conic.

In Section~\ref{sec:aff} we use this family to extend the framed
period map across \(b=0\) and show that the affine hypersurface
complement \(\{D\ne 0\}\) has fundamental group \(\Lambda\times\Z\).
In Section~\ref{sec:proj} we pass to the projective complement and
realize \(\Lambda\) as the fundamental group of a cyclic cover of
degree \(40\). Finally, in Section~\ref{sec:plane} we use the Lefschetz
hyperplane theorem to pass to a general plane section without
changing the fundamental group of the complement.

\subsection{Lean formalization of the main result}\label{sec:lean}
  A Lean formalization of a version of the main result is available at \cite{Lean}. The Lean verification comes with the usual caveats (one needs to check that the natural-language statement has been translated correctly into Lean, that no bug in Lean has been exploited, etc.). Moreover, the current formalization was generated almost entirely by LLMs, including the translation of the main theorem from natural language into Lean. For this reason, the currently linked Lean code should be treated strictly as a supplementary resource for those with experience in formal verification. 

  The Lean formalization focuses on proving that there exists a geometrically integral plane curve of degree $40$ over $\mathbb{Q}$ whose complex complement has a non-residually finite fundamental group. The strategy is similar to the one outlined in this manuscript, but there are differences, and there is no guarantee or expectation that the various intermediate results in this manuscript have also been formalized in Lean.

\Needspace{8\baselineskip}
\subsection*{Funding and open access}
Note the top disclaimer -- this is not yet a regular preprint.
Regardless, we want to acknowledge funding appropriately. The second
author (ML) was supported by the National Science Centre, Poland, grant
number 2023/51/D/ST1/02294. For the purpose of Open Access, the authors
have applied a CC-BY public copyright licence to any Author Accepted
Manuscript (AAM) version arising from this submission.

\section{Deligne's extension and framed abelian threefolds}\label{sec:group}

We work over \(\C\). For a complex analytic space \(Z\), we choose a
base point \(z\) and write \(\pi_1(Z)\) for the topological fundamental
group \(\pi_1(Z,z)\). From now on we omit base points from the notation
and choose them compatibly with the maps under consideration. For a
complex algebraic variety \(Z\), we write \(\pi_1(Z)\) for
\(\pi_1(Z^{\an})\).

In the definition of the finite residual \(R(L)\) of a group \(L\)
we may intersect all subgroups of finite index in \(L\), including
those that are not normal. Indeed, for each such subgroup \(J\) the
action of \(L\) on \(L/J\) has a normal kernel of finite index
contained in \(J\). Thus
\[
 R(L)=\ker(L\to\widehat L)=\bigcap_{\substack{J\le L\\ {[L:J]<\infty}}}J .
\]

\subsection{The arithmetic obstruction}
Put \(G=\Sp_6(\R)\), \(\Gamma=\Sp_6(\Z)\), and let
\(\rho:\widetilde G\to G\) be the universal covering homomorphism.
Path lifting identifies \(\ker\rho\) with \(\pi_1(G)\).
Since \(\widetilde G\) is connected, the conjugacy class of each
element of the discrete kernel is a single point. Thus \(\ker\rho\)
is central.

Identify \(\R^6\) with \(\C^3\) via \((x,y)\mapsto x+iy\).
To compute \(\pi_1(G)\), write \(A\in G\) in polar form \(A=UP\),
where \(P=(A^{\mathsf T}A)^{1/2}\) and \(U=AP^{-1}\).
The homotopy \(A\mapsto UP^{1-t}\), \(0\le t\le1\), gives a
deformation retraction of \(G\) onto
\(G\cap\mathrm O(6)=U(3)\) \cite[\S5.6]{AD}.
The complex determinant \(U(3)\to S^1\) induces an isomorphism
on fundamental groups \cite[end of \S5.6]{AD}.
Thus the winding number of \(\det_{\C}U\) along a loop identifies
\(\pi_1(G)\) with \(\Z\). For a generator \(k\) of \(\ker\rho\)
we obtain the central extension
\begin{equation}\label{eq:extension}
 1\longrightarrow\langle k\rangle\longrightarrow
 \Lambda:=\rho^{-1}(\Gamma)\xrightarrow{\rho}\Gamma\longrightarrow1.
\end{equation}

\begin{theorem}[Deligne]\label{thm:deligne}
Every subgroup of finite index in \(\Lambda\) contains \(k^2\).
More precisely,
\begin{equation}\label{eq:deligne}
                         R(\Lambda)=\langle k^2\rangle.
\end{equation}
\end{theorem}

Deligne \cite{Deligne} proves that \(k^2\) belongs to every subgroup
of finite index in \(\Lambda\). Funar and Pitsch
\cite[\S3.2, (13)--(14) and the following paragraph]{FP}
describe \(R(\Lambda)\) as the kernel of a homomorphism on \(\ker\rho\).
For \(\Q\) and its real place, this homomorphism is
\(\ker\rho\to\{\pm1\}\), \(k^n\mapsto(-1)^n\).
Thus \(R(\Lambda)=\langle k^2\rangle\).

If \(L'\subset L\) has finite index, then \(R(L')=R(L)\) inside
\(L\). Indeed every subgroup of finite index in \(L'\) has finite
index in \(L\), and every subgroup of finite index in \(L\) meets
\(L'\) in a subgroup of finite index in \(L'\). Thus the inclusion of \(\Lambda\) as a finite-index
subgroup of \(\pi_1(X)\) gives \(R(\pi_1(X))=R(\Lambda)\).
A surjection onto \(\Lambda\) alone would give no such conclusion,
since even a free group can have this quotient.

\subsection{Meridians}\label{sec:meridians}
Let \(M\) be a connected complex manifold and \(E\subset M\) a
proper closed analytic subset. For each irreducible component of
\(E\) of codimension one, choose a smooth point of that component
away from all the others. Take a small complex disk transverse to
the component at this point. Its positively oriented boundary,
joined to the base point by a path in \(M\setminus E\), defines
a \emph{positive meridian} up to conjugacy
\cite[Def.~2.1 and Lemma~2.2]{CE},~\cite[\S1, p.~310]{Nori}.

The homomorphism \(\pi_1(M\setminus E)\to\pi_1(M)\) is surjective.
Its kernel is normally generated by these meridians
\cite[\S1, Facts~1.2--1.3]{Nori}. We write \(\nc{\cdot}\) for normal
closure. In particular, deleting a subset of codimension at least
two preserves the fundamental group.

More generally, suppose a holomorphic map from a disk with parameter
\(t\) sends its center to the chosen smooth point and pulls a local
equation of the component back to \(t^m u(t)\), where \(u(0)\ne0\).
In local coordinates the complement retracts onto a punctured
transverse disk. Since \(u\) has winding number zero on a sufficiently
small circle, the image of this circle represents the \(m\)-th power
of the meridian.

\subsection{The space of frames}
Let \(\mathcal A_3\) be the moduli stack of principally polarized
abelian threefolds. For a complex scheme \(S\), we define
\(Y_{\rm all}(S)\) to be the set of isomorphism classes of
triples \((J,\lambda,\eta)\), where \(J\to S\) is an abelian
scheme of relative dimension three, \(\lambda\) is a principal
polarization and \(\eta\) is an isomorphism of vector bundles
\[
           \eta:\OO_S^{\oplus 3}\iso e^*\Omega^1_{J/S}.
\]
Here \(e:S\to J\) is the identity section. The images
\(\eta_0,\eta_1,\eta_2\) of the standard basis form an ordered
basis of invariant differentials on \(J/S\), called a \emph{frame}.
An isomorphism of triples is an isomorphism \(u:J\to J'\) of
polarized abelian schemes over \(S\) such that \(u^*\eta'_i=\eta_i\)
for all \(i\). In particular, inversion identifies
\((J,\lambda,\eta)\) and \((J,\lambda,-\eta)\). Pullback of
triples along \(T\to S\) defines the map
\(Y_{\rm all}(S)\to Y_{\rm all}(T)\).

Let \(\mathcal E\) be the Hodge bundle on \(\mathcal A_3\)
\cite[\S\S1--2]{CFG}. Its pullback along a family \((J,\lambda)\)
over \(S\) is the rank-three bundle \(\mathcal E_J=e^*\Omega^1_{J/S}\).
An object of \(\operatorname{Tot}_{\mathcal A_3}(\mathcal E^{\oplus3})\)
over \(S\) is a tuple \((J\to S,\lambda,\eta_0,\eta_1,\eta_2)\)
with \((J,\lambda)\in\mathcal A_3(S)\) and
\(\eta_i\in H^0(S,\mathcal E_J)\). The projection to \(\mathcal A_3\)
forgets the three sections and retains \((J,\lambda)\).

The \emph{frame bundle} \(\Fr_{\mathcal A_3}(\mathcal E)\) is the
open substack where \(\eta_0\wedge\eta_1\wedge\eta_2\) generates
\(\det\mathcal E_J\) at every geometric point of \(S\). For a fixed
family \((J,\lambda)\) over \(S\), we have
\[
 S\times_{\mathcal A_3}\Fr_{\mathcal A_3}(\mathcal E)
   \simeq\underline{\mathrm{Isom}}_S(\OO_S^{\oplus3},\mathcal E_J).
\]
In a local basis of \(\mathcal E_J\), a frame is an invertible
matrix whose columns give the three sections. Thus this pullback is a
\(\GL_{3,S}\)-torsor.

Let \(\mathcal A_3^\ind\) be the open locus of threefolds that
admit no nontrivial product decomposition as polarized abelian
varieties. We put
\[
            Y=Y_{\rm all}\times_{\mathcal A_3}\mathcal A_3^\ind .
\]
Thus \(Y(S)\) consists of the classes in \(Y_{\rm all}(S)\)
for which every geometric fiber of \((J,\lambda)\) is
indecomposable. We usually suppress \(\lambda\) from the notation.

\begin{lemma}\label{lem:Y}
The moduli problems \(Y_{\rm all}\) and \(Y\) are represented by
smooth varieties of dimension \(15\).
There are natural isomorphisms
\[
                  \pi_1(Y)\iso\pi_1(Y_{\rm all})\simeq\Lambda .
\]
\end{lemma}
\begin{proof}
Let \((J,\lambda,\eta)\) represent a point of \(Y_{\rm all}(\C)\),
where \(\eta=(\eta_0,\eta_1,\eta_2)\) is an ordered basis of
invariant differentials on \(J\). An automorphism \(u\) of this
triple is a group automorphism of \(J\) preserving \(\lambda\) and
satisfying \(u^*\eta_i=\eta_i\) for each \(i\). Since the three
covectors \(\eta_i(0)\) form a basis of \(T_0^*J\), we have
\(d_0u=\mathrm{id}_{T_0J}\). The exponential map
\(\exp_J:T_0J\to J(\C)\) is surjective and satisfies
\(u\circ\exp_J=\exp_J\circ d_0u\)
\cite[Ch.~I, Prop.~2.1 and Th.~2.9]{Milne}. Hence \(u=\mathrm{id}_J\).

Thus \(\Fr_{\mathcal A_3}(\mathcal E)\) has trivial stabilizers and
we may identify it with the functor \(Y_{\rm all}\) of isomorphism
classes. To realize it as a scheme, take the smooth quasi-projective
fine moduli scheme of principally polarized abelian threefolds with
full symplectic level three and form its Hodge frame bundle
\cite[Th.~7.9 and the subsequent remark]{GIT},~\cite[arXiv version, \S2.1]{LRZ}. The change-of-level
group \(\Sp_6(\mathbb F_3)\) acts freely on this bundle since
a framed polarized threefold has no nontrivial automorphisms.
The quotient exists as a scheme and the projection is a
finite \'etale torsor \cite[Tag~07S7]{Stacks}. The quotient represents
\(Y_{\rm all}\), since level structures form such a torsor over each
framed family. Its dimension is \(6+9=15\).

A marking is a symplectic isomorphism \(H_1(J,\Z)\simeq\Z^6\)
for the alternating form given by \(\lambda\). Siegel space
\(\HH_3=G/U(3)\) parametrizes marked principally polarized
threefolds \cite[\S2, (4)]{Hain}. Thus
\(Y_{\rm all}^{\an}\) is the quotient of the Hodge frame bundle over
\(\HH_3\) by changes of marking in \(\Gamma\). The polarization supplies
a Hermitian metric, and polar decomposition gives a \(\Gamma\)-equivariant
retraction onto the bundle of unitary frames. Choose a unitary frame over
the identity coset \(o=U(3)\in G/U(3)\). The orbit map of this
frame identifies
\(G\) with the bundle of unitary frames, since the stabilizer
\(U(3)\) of \(o\) acts simply transitively on the unitary frames
over \(o\). Thus \(Y_{\rm all}^{\an}\) retracts onto
\(\Gamma\backslash G\), with universal cover \(\widetilde G\) and
deck group \(\Lambda\).

Every decomposable threefold is a product of a polarized elliptic
curve and a polarized abelian surface. These factors vary in
dimensions \(1\) and \(3\), respectively, so the decomposable locus
has codimension at least two in \(\mathcal A_3\). The same holds
for its inverse image in \(Y_{\rm all}\). Section~\ref{sec:meridians}
therefore gives \(\pi_1(Y)\simeq\pi_1(Y_{\rm all})\).
\end{proof}

\section{The framed Torelli double cover}\label{sec:quartics}

Let \(\mathcal M_3\) be the moduli stack of smooth proper connected
curves of genus three. The Torelli morphism \(\tau\) sends a curve \(C\)
to its Jacobian \(\Jac(C)\) with its canonical principal polarization
\(\lambda_C\). We define \(\widetilde Y\) and \(q\) by the Cartesian
square
\begin{equation}\label{eq:torelli}
\begin{tikzcd}[column sep=3.5em,row sep=1.6em]
 \widetilde Y \arrow[r] \arrow[d,"q"'] & \mathcal M_3 \arrow[d,"\tau"]\\
 Y \arrow[r] & \mathcal A_3^\ind
\end{tikzcd}
\end{equation}
For a family of curves \(\pi:\mathcal C\to S\) and its Jacobian
\(J\to S\), the tangent space description of the Picard scheme and
relative duality give
\[
        e^*\Omega^1_{J/S}
        \simeq (R^1\pi_*\OO_{\mathcal C})^\vee
        \simeq \pi_*\omega_{\mathcal C/S}.
\]
These identifications commute with base change. Thus \(\widetilde Y\)
parametrizes curves with an ordered basis of regular differentials,
and \(q\) sends \((C,\eta)\) to \((\Jac(C),\lambda_C,\eta)\) via
these identifications. Define an involution \(\iota\)
of \(\widetilde Y\) by \(\iota(C,\eta)=(C,-\eta)\), where
\(-\eta=(-\eta_0,-\eta_1,-\eta_2)\). Write \(H\subset Y\) for the reduced locus of framed hyperelliptic
Jacobians, and put \(Y^\circ=Y\setminus H\).
We write \(\sqrt[2]{(Y,H)}\) for the
second root stack of \(Y\) along \(H\), which Cadman
\cite[Definition~2.2.4]{Cadman} denotes by \(Y_{H,2}\).

\begin{lemma}\label{lem:stacky}
The morphism \(q\) is a finite flat double cover with involution
\(\iota\). Its ramification divisor \(R\) is smooth
and maps isomorphically onto the smooth divisor \(H\). Over \(Y\) we have
\[
        \widetilde Y/\mu_2\simeq Y,\qquad
        [\widetilde Y/\mu_2]\simeq\sqrt[2]{(Y,H)} .
\]
\end{lemma}
\begin{proof}
In genus three the Torelli morphism to the indecomposable locus is
representable, finite and flat of degree two, and is \'etale away
from the hyperelliptic locus. See \cite[arXiv version, \S4, before Lemma~4.2 and
proofs of Proposition~4.4 and Lemma~4.5]{DLP}. These assertions
pass to \(q\). In particular \(\widetilde Y\) is a scheme, smooth
because it is a frame bundle over the smooth stack \(\mathcal M_3\).

Inversion \([-1]\) on \(\Jac(C)\) preserves \(\lambda_C\) and
satisfies \([-1]^*(-\eta_i)=\eta_i\) for every \(i\). It therefore
identifies \(q(C,-\eta)\) with \(q(C,\eta)\) in \(Y\), so
\(q\circ\iota=q\). On \(\widetilde Y\), the two frames define
the same point precisely when an automorphism of \(C\) acts as
\(-1\) on all its regular differentials. If \(C\) is
nonhyperelliptic, such an automorphism would fix the canonical
embedding pointwise and hence be the identity. If \(C\) is
hyperelliptic, the involution of the double cover \(C\to\PP^1\)
acts as \(-1\) on the differentials. Indeed, an invariant
differential would descend to a regular differential on \(\PP^1\).
Thus \(\iota\) exchanges the two points over each point of \(Y^\circ\)
and fixes precisely the framed hyperelliptic curves. Here we use
that every indecomposable principally polarized abelian threefold
is the Jacobian of a unique curve up to isomorphism
\cite[Cor.~7]{Hain}, \cite[arXiv version, \S4, p.~27]{DLP}.

The trace map divided by two splits \(q_*\OO_{\widetilde Y}\)
as the direct sum of \(\OO_Y\) and an invertible sheaf on which
\(\iota\) acts by \(-1\). On an affine open \(\Spec B\subset Y\)
where this sheaf has a generator \(u\), the square \(u^2\) is
invariant. Thus the cover has equation \(u^2=h\) for some \(h\in B\),
and \(\iota\) sends \(u\) to \(-u\). Smoothness of
\(\widetilde Y\) implies \(dh\ne0\) where \(h=0\). Thus \(h\) cuts
out \(H\) with multiplicity one and \(R=V(u)\) maps isomorphically
onto \(H\).

Write \(s_H\) and \(s_R\) for the canonical sections of \(\OO_Y(H)\)
and \(\OO_{\widetilde Y}(R)\). Over a map \(f:T\to Y\), an object of
\(\sqrt[2]{(Y,H)}\) consists of a line bundle \(L\) on \(T\), a section
\(\sigma\) of \(L\) and an isomorphism
\(L^{\otimes 2}\simeq f^*\OO_Y(H)\) carrying
\(\sigma\otimes\sigma\) to \(f^*s_H\).
Since \(q^*H=2R\), the pair \((\OO_{\widetilde Y}(R),s_R)\) defines
such an object over \(\widetilde Y\). It is \(\mu_2\)-equivariant because
\(\iota\) preserves \(R\). Locally the induced map from
\([\widetilde Y/\mu_2]\) is the presentation
\[
     [\Spec B[u]/(u^2-h)\,/\,\mu_2]
             \simeq \sqrt[2]{(\Spec B,V(h))}
\]
of \cite[Example~2.4.1]{Cadman}. It is therefore an isomorphism.
The invariant ring is \(B\), which gives the assertion about the
coarse quotient.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Quartic equations and the sign of the frame}
Let \(W=\C[x_0,x_1,x_2]_4\) again be the \(15\)-dimensional space
of ternary quartics, and let \(\Delta\) be the corresponding
discriminant, as in Section~\ref{sec:construction}.
The open subset \(A=\{N\in W:\Delta(N)\ne0\}\)
parametrizes equations of smooth plane quartics. For \(N\in A\)
write \(C_N=V(N)\subset\PP^2\). Relative adjunction for the
universal plane quartic over \(A\) gives the residue frame
\begin{equation}\label{eq:res}
 \eta_i(N)=\Res_{C_N}\frac{x_i\Omega}{N},\qquad
 \Omega=\sum_{i=0}^2(-1)^i x_i\,dx_0\wedge\cdots
                         \wedge\widehat{dx_i}\wedge\cdots\wedge dx_2 .
\end{equation}
For \(c\in\C^\times\) the residue formula gives
\(\eta_i(cN)=c^{-1}\eta_i(N)\). In particular, replacing \(N\) by
\(-N\) leaves the curve fixed and negates its frame.

\begin{lemma}\label{lem:chart}
The residue construction induces algebraic isomorphisms
\[
 \begin{aligned}
     \alpha:A&\iso\widetilde Y\setminus R,
             &N&\longmapsto(C_N,\eta(N)),\\
     j:A/\mu_2&\iso Y^\circ,
             &[N]&\longmapsto(\Jac(C_N),\eta(N)),
 \end{aligned}
\]
where the action on \(A\) is \(N\mapsto-N\).
\end{lemma}
\begin{proof}
The residue frame defines a morphism \(A\to\widetilde Y\setminus R\).
Over any algebraically closed extension of \(\C\), a frame
\((\eta_0,\eta_1,\eta_2)\) on a nonhyperelliptic curve of genus three
determines a canonical embedding as a plane quartic \(C_N\).
This embedding identifies \(x_i|_{C_N}\) with \(\eta_i\), while
adjunction sends \(x_i|_{C_N}\) to \(\eta_i(N)\) in \eqref{eq:res}.
These two isomorphisms \(\OO_{C_N}(1)\simeq\omega_{C_N}\) differ
by a nonzero scalar, since \(C_N\) is proper and connected. Thus
a unique scalar multiple of \(N\) gives the prescribed frame.
An isomorphism preserving the frame preserves the canonical
coordinates, so the morphism is bijective on geometric points.

The morphism is separated and quasi-finite. Its target is smooth
and irreducible, the latter by surjectivity from \(A\). In
characteristic zero the generic degree is one by geometric
injectivity. Zariski's main theorem \cite[Tag~05K0]{Stacks}
therefore makes it an open immersion into the normal target,
and surjectivity makes it an isomorphism. The first isomorphism
carries \(N\mapsto-N\) to \(\iota\). The second follows by taking
quotients by these involutions.
\end{proof}

\section{A fixed conic and its branch divisor}\label{sec:conic}

Let \(W=\C[x_0,x_1,x_2]_4\) again be the space of ternary
quartic forms. We fix the conic \(K=V(Q)\) with
\(Q=x_0x_2-x_1^2\) and write \(\nu:\PP^1\iso K\) for the map
\([u:v]\mapsto[u^2:uv:v^2]\). Call \(P\in W\) \emph{good} if the
binary octic \(\nu^*P\) has eight distinct zeros. For instance
\(P_*=x_0^4+x_2^4\) is good. Every binary octic occurs, by the
restriction sequence
\[
 0\longrightarrow\OO_{\PP^2}(2)\xrightarrow{\cdot Q}
 \OO_{\PP^2}(4)\longrightarrow\OO_K(4)\longrightarrow0
\]
and the vanishing of \(H^1(\PP^2,\OO(2))\).

The canonical image of a hyperelliptic curve of genus three is a
smooth conic. We choose coordinates in which this conic is \(K\).
The double conic \(Q^2=0\) alone does not determine the eight
branch points of the map to \(K\). To retain them, we introduce a
variable \(y\) of weight two. For \((a,P)\in\A^1\times W\) we
consider the following equations in weighted projective coordinates
\([x_0:x_1:x_2:y]\) of weights \(1,1,1,2\).
\begin{equation}\label{eq:family}
      Q-ay=0,\qquad y^2+P=0\qquad\text{in }\PP(1,1,1,2).
\end{equation}
This model occurs in \cite[Prop.~1.2, (1-1)]{LLLR}. Kuno uses the
same fixed-conic degeneration in \cite[\S7]{Kuno}.
For \(a\ne0\) the plane equation is \(F=Q^2+bP=0\) with \(b=a^2\).
At \(a=0\) we obtain the double cover of \(K\) branched along
\(V(P|_K)\).

\begin{lemma}\label{lem:smoothing}
For every good \(P\), the equations \eqref{eq:family} define a smooth
proper family of genus-three curves near \((0,P)\). Under adjunction,
the sections \(x_0,x_1,x_2\) give a basis of relative differentials.
We can choose the common sign so that for \(a\ne0\) this basis
agrees with the residue frame for
\begin{equation}\label{eq:N}
                          N=(Q^2+bP)/a .
\end{equation}
The substitution \((a,y)\mapsto(-a,-y)\) negates the frame.
\end{lemma}
\begin{proof}
The only point of \(\PP(1,1,1,2)\) at which \(x_0,x_1,x_2\) all
vanish is \(v=[0:0:0:1]\). At \(v\) the equation \(y^2+P=0\)
fails, so every fiber lies in the complement of \(v\). Projection
to \([x_0:x_1:x_2]\) identifies this complement with the total
space of \(\OO_{\PP^2}(2)\), with fiber coordinate \(y/x_i^2\)
on the chart \(x_i\ne0\).

At \(a=0\) the differentials of \(Q-ay\) and \(y^2+P\) in the
fiber variables are independent. Where \(y\ne0\), this follows
from smoothness of \(K\) and the derivative \(2y\). Where \(y=0\),
the eight simple zeros of \(\nu^*P\) imply that \(V(P)\) and \(K\)
meet transversely. Properness allows us to remove
the image of the locus where independence fails. The central double
cover is connected since it is branched, and Riemann--Hurwitz gives
\(2g-2=-4+8\).

Let \(r:\operatorname{Tot}(\OO_{\PP^2}(2))\to\PP^2\) be the
projection. Its vertical tangent bundle is \(r^*\OO_{\PP^2}(2)\),
so the canonical bundle of the total space is
\(r^*(\omega_{\PP^2}\otimes\OO_{\PP^2}(-2))=r^*\OO_{\PP^2}(-5)\).
Since the equations in \eqref{eq:family} have degrees \(2\) and \(4\),
adjunction identifies the relative dualizing sheaf of the family
with the restriction of \(r^*\OO_{\PP^2}(1)\).
The linear forms \(x_i\) are independent since neither a smooth conic
nor a smooth plane quartic lies in a line. They give a frame by
cohomology and base change. On the chart \(x_0=1\) it is given up
to a common sign by the iterated residues of
\[
       \frac{x_i\,dx_1\wedge dx_2\wedge dy}{(Q-ay)(y^2+P)} .
\]
For \(a\ne0\) elimination of \(y\) contributes \(-1/a\), and the
second denominator becomes \(F/a^2\). We choose the common sign
to obtain \(a\eta(F)=\eta(N)\). The substitution \((a,y)\mapsto(-a,-y)\)
preserves both denominators and negates \(dy\). It therefore negates
each of the three residues.
\end{proof}

\begin{corollary}\label{cor:irr}
The divisors \(R\) and \(H\) are irreducible.
\end{corollary}
\begin{proof}
Let \(C\) be a hyperelliptic curve of genus three and choose a
double cover \(\pi:C\to\PP^1\). The canonical map of \(C\) is the
composite of \(\pi\) with the quadratic Veronese embedding.
By Riemann--Hurwitz the branch divisor \(B\) of \(\pi\) consists of
eight distinct points. As in the proof of Lemma~\ref{lem:stacky},
half the trace gives a splitting
\(\pi_*\OO_C=\OO_{\PP^1}\oplus L^{-1}\), where \(L^{-1}\) is the
line bundle of sections of trace zero. Multiplication
\(L^{-1}\otimes L^{-1}\to\OO_{\PP^1}\) gives a section \(s\) of
\(L^{\otimes 2}\). In a local trivialization of \(L\) the cover has
equation \(y^2=s\), so \(s\) vanishes precisely at the branch points,
each with multiplicity one since \(C\) is smooth.

Thus \(L\) is a square root of \(\OO_{\PP^1}(8)\) in the sense that
\[
 L\otimes L\simeq\OO_{\PP^1}(B)\simeq\OO_{\PP^1}(8).
\]
Every line bundle on \(\PP^1\) is isomorphic to \(\OO_{\PP^1}(d)\)
for a unique integer \(d\) \cite[Tag~0BXJ]{Stacks}. Thus \(2d=8\)
and \(L\simeq\OO_{\PP^1}(4)\). Two sections of \(\OO_{\PP^1}(8)\)
with divisor \(B\) differ by a scalar \(c\in\C^\times\). If
\(r^2=c\), the change \(y\mapsto ry\) identifies the covers
\(y^2=s\) and \(y^2=cs\). Hence \(B\) determines \(\pi\) up to
isomorphism over \(\PP^1\).

Under \(\nu:\PP^1\iso K\), the coordinate \(y\) of weight two
in \eqref{eq:family} takes values in
\(\nu^*\OO_K(2)\simeq\OO_{\PP^1}(4)\).
Choose \(P\in W\) with \(\nu^*P=-s\) by the restriction sequence
at the start of this section. Then \(P\) is good and the fiber
at \((0,P)\) is the cover \(y^2=s\). We obtain every framed
hyperelliptic curve by varying \(P\) and applying \(\GL_3\) to the
basis of Lemma~\ref{lem:smoothing}. Thus \(R\) is the image of the
product of the open set of good quartics in \(W\) with \(\GL_3\).
This product is irreducible, so \(R\) is irreducible as well.
Lemma~\ref{lem:stacky} gives \(R\simeq H\).
\end{proof}

\subsection{The normalized discriminant}
The order of vanishing of the plane discriminant at the double conic
can be read off from the degree of the binary octic discriminant.
This also determines exactly where the model at \(a=0\) is smooth.

\begin{lemma}\label{lem:disc}
The discriminant \(\Delta(Q^2+bP)\) vanishes to order \(14\)
along \(b=0\). The polynomial \(D(b,P)=b^{-14}\Delta(Q^2+bP)\)
is irreducible and satisfies
\begin{equation}\label{eq:D}
 D(0,P)=c\,\Disc_8(\nu^*P),\qquad c\in\C^\times ,
\end{equation}
where \(\Disc_8\) is the reduced discriminant of a binary octic.
\end{lemma}
\begin{proof}
The reduced ternary quartic discriminant is irreducible of degree
\(3(4-1)^2=27\) \cite[arXiv version, Prop.~3.1.1]{LRZ}. Write
\(\Delta(Q^2+bP)=\sum_{j=m}^{27} b^j T_j(P)\) with \(T_m\ne0\).
Here \(m>0\), each \(T_j\) is homogeneous of degree \(j\) and
\(T_{27}=\Delta\).

We claim that \(T_m(P)\ne0\) for every good \(P\). By
Lemma~\ref{lem:smoothing}, all the quartics over \(b\ne0\) near
\((0,P)\) are smooth. Indeed the image of the nonsmooth locus
in the parameter space is closed by properness and the finiteness
of \(a\mapsto a^2\). The polynomial \(b^{-m}\Delta(Q^2+bP)\) has
no factor \(b\), so every component of its zero set is the closure
of its part over \(b\ne0\). No such component passes through \((0,P)\).

The binary octic discriminant is irreducible of degree \(2(8-1)=14\).
The repeated-root locus is parametrized by \(\ell^2G\) with \(\ell\)
linear and \(G\) a sextic. The root-difference formula gives the
degree and a simple zero at a general double root, as one sees by
splitting the pair with \(z^2-t\). Restriction to \(K\) is a
surjective linear map, so \(\Disc_8(\nu^*P)\) remains irreducible
in the polynomial ring on \(W\). Since \(V(T_m)\) is contained in
its zero locus, every irreducible factor of \(T_m\) is associated
to this discriminant. The only positive multiple of \(14\) at most
\(27\) is \(14\), proving \eqref{eq:D}.

After inverting \(b\), the coordinate change
\((b,P)\mapsto(b,Q^2+bP)\) identifies \(D\) with the irreducible
quartic discriminant up to a unit. Since \(b\nmid D\), this proves
irreducibility. For the multiplicity and the leading binary
discriminant see also \cite[Prop.~2.1 and Example~3.1]{AC} and
\cite[Prop.~5.6, (5-4)]{LLLR}.
\end{proof}

\section{The affine complement and the first meridian}\label{sec:aff}

We now compute the fundamental group of the affine complement
\(X_0=\{(b,P)\in\A^1\times W\mid D(b,P)\ne0\}\).
We first work over \(b\ne0\) and then restore the divisor \(b=0\).
Put
\[
        B_0=X_0\cap V(b),\qquad X_0^\circ=X_0\setminus B_0 .
\]
By \eqref{eq:D}, \(B_0\) is the open set of good quartics in the
hyperplane \(b=0\). In particular it is a smooth irreducible divisor.
Let \(\widetilde X_0=\{(a,P)\mid D(a^2,P)\ne0\}\) and let
\(\widetilde X_0\to X_0\) send \((a,P)\) to \((a^2,P)\).
The family \eqref{eq:family} is smooth over \(\widetilde X_0\), with
the ordered basis from Lemma~\ref{lem:smoothing}. This follows at \(a=0\) from
Lemmas~\ref{lem:smoothing} and~\ref{lem:disc}, and elsewhere from
\(\Delta(Q^2+bP)=b^{14}D\ne0\).

\subsection{The open comparison}
Let \(\widetilde p:\widetilde X_0\to\widetilde Y\) classify the curves
in \eqref{eq:family} with the basis of Lemma~\ref{lem:smoothing}.
That lemma gives \(\widetilde p(-a,P)=\iota(\widetilde p(a,P))\).
Since \(q\circ\iota=q\), the composite \(q\circ\widetilde p\)
descends to a morphism \(p:X_0\to Y\), which we call the
\emph{framed period map}. Indeed \(X_0\) is the quotient of
\(\widetilde X_0\) by \((a,P)\mapsto(-a,P)\). The fibers at
\(a=0\) are hyperelliptic, while those at \(a\ne0\) are smooth
plane quartics. Thus \(p^{-1}(H)\) has support \(B_0\).

\begin{lemma}\label{lem:open}
Let \(\Gm=\A^1_{\C}\setminus\{0\}\). The morphism
\(\Phi=(p,D):X_0\to Y\times\Gm\) restricts to an isomorphism
\begin{equation}\label{eq:open}
         X_0^\circ\iso Y^\circ\times\Gm .
\end{equation}
\end{lemma}
\begin{proof}
Over \(b\ne0\) put \(d=D(b,P)\), choose \(a^2=b\) and put
\(N=(Q^2+bP)/a\) as in \eqref{eq:N}. The homogeneity of
\(\Delta\) and the definition of \(D\) give
\begin{equation}\label{eq:key}
   \Delta(N)=a^{-27}\Delta(Q^2+bP)=a^{-27}b^{14}d=ad.
\end{equation}
Use \(j\) from Lemma~\ref{lem:chart} to write a point of
\(Y^\circ\) as the class \([N]=\{N,-N\}\). In these coordinates
\(\Phi|_{X_0^\circ}\) and its proposed inverse are given by
\begin{equation}\label{eq:inverse}
\begin{aligned}
 (b,P)&\longmapsto
      \left(\left[\frac{Q^2+bP}{a}\right],D(b,P)\right),
                                    &&a^2=b,\\
 ([N],d)&\longmapsto
      \left(a^2,\frac{aN-Q^2}{a^2}\right),
                                    &&a=\Delta(N)/d .
\end{aligned}
\end{equation}
The first formula is independent of the choice of square root.
In the second, replacing \(N\) by \(-N\) negates \(a\), leaving
\(a^2\) and \(aN\) unchanged. Both formulas descend from regular
maps on the covers \(\widetilde X_0|_{X_0^\circ}\to X_0^\circ\)
and \(A\times\Gm\to Y^\circ\times\Gm\), respectively. Equation~\eqref{eq:key}
recovers \(a\) in one direction. In the other,
\(D=a^{-28}\Delta(aN)=a^{-1}\Delta(N)=d\), proving the assertion.
\end{proof}

\subsection{Crossing the hyperelliptic divisor}
By Lemma~\ref{lem:chart}, a framed nonhyperelliptic curve
\((C,\eta)\) determines a unique quartic equation
\(N=\alpha^{-1}(C,\eta)\) whose residue frame is \(\eta\).
Indeed, multiplying \(N\) by \(c\in\C^\times\) multiplies each
residue differential by \(c^{-1}\), so \(\eta\) fixes the scalar
in \(N\). We can therefore define an invertible regular function
\[
 \delta:\widetilde Y\setminus R\longrightarrow\Gm,\qquad
 (C,\eta)\longmapsto\Delta\bigl(\alpha^{-1}(C,\eta)\bigr).
\]
For a hyperelliptic curve the canonical image is a conic, so this
formula gives no value on \(R\). We use the family
\eqref{eq:family} to determine how \(\delta\) behaves along \(R\).

\Needspace{13\baselineskip}
\begin{proposition}[The pullback of the framed double cover]\label{lem:contact}
The function \(\delta\) extends uniquely to a regular function \(t\)
on \(\widetilde Y\). It vanishes to order one along \(R\) and
nowhere else, so \(\operatorname{div}(t)=R\).
There is a regular function \(g\) on \(Y\) such that
\begin{equation}\label{eq:contact}
 q^*g=t^2,\qquad \operatorname{div}(g)=H,\qquad
 p^*g=bD^2,\qquad p^*H=B_0 .
\end{equation}
The following square of double covers is Cartesian.
\begin{equation}\label{eq:pullback}
\begin{tikzcd}[column sep=4em,row sep=1.45em]
 \widetilde X_0\arrow[r,"\widetilde p"]\arrow[d,"a^2=b"'] &
 \widetilde Y\arrow[d,"q"]\\
 X_0\arrow[r,"p"'] &Y
\end{tikzcd}
\end{equation}
\end{proposition}
\begin{proof}
Regard \(\delta\) as a rational function on \(\widetilde Y\).
It has no zeros or poles off \(R\), and \(R\) is irreducible by
Corollary~\ref{cor:irr}. Thus \(\operatorname{div}(\delta)=mR\)
for some integer \(m\), possibly negative. At any point of \(R\)
let \(u\) be a local equation for \(R\). Since \(\widetilde Y\) is
smooth, its local rings are factorial \cite[Tag~0AG0]{Stacks}.
After cancellation the only prime factor that can occur in
\(\delta\) is \(u\), so \(\delta=u^m v\) with \(v\) a local unit.

To compute \(m\), take \(P_*=x_0^4+x_2^4\) and consider the arc
\(\gamma(a)=\widetilde p(a,P_*)\) near \(a=0\).
Since \(P_*\) is good, \eqref{eq:D} gives \(D(0,P_*)\ne0\).
The point \(\gamma(0)\) lies on \(R\), while \(\gamma(a)\) lies off
\(R\) for \(a\ne0\) near zero. Choose \(u\) and \(v\) as above at
\(\gamma(0)\). The order of contact
\(e=\ord_{a=0}(u\circ\gamma)\) is a positive integer.
For \(a\ne0\), Lemma~\ref{lem:smoothing} and \eqref{eq:key} give
\[
 \delta(\gamma(a))
 =\Delta\!\left(\frac{Q^2+a^2P_*}{a}\right)
 =a^{-27}\Delta(Q^2+a^2P_*)=aD(a^2,P_*).
\]
The factor \(\Delta(Q^2+a^2P_*)=a^{28}D(a^2,P_*)\) has order
\(28\) at \(a=0\). The factor \(a^{-27}\) thus leaves a simple zero.
Since \(v\circ\gamma\) is a unit, we obtain
\[
 1=\ord_{a=0}(\delta\circ\gamma)
   =m\,\ord_{a=0}(u\circ\gamma)=me .
\]
It follows that \(m=e=1\). As \(m\) is the coefficient of the
irreducible divisor \(R\) in \(\operatorname{div}(\delta)\),
the local expression \(\delta=uv\) holds at every point of \(R\).
It gives a regular extension with a simple zero. These local
extensions agree on overlaps because they agree off \(R\), giving
the unique function \(t\) with \(t|_{\widetilde Y\setminus R}=\delta\).

By Lemma~\ref{lem:chart}, \(\iota(\alpha(N))=\alpha(-N)\).
Since \(\Delta\) has odd degree, \(\iota^*t=-t\) on
\(\widetilde Y\setminus R\) and hence on all of \(\widetilde Y\).
Thus \(t^2\) descends
to a regular function \(g\) on \(Y\). Since
\(q^*\operatorname{div}(g)=2R=q^*H\) and \(q\) is faithfully flat,
we have \(\operatorname{div}(g)=H\).

In the local equation \(u^2=h\) for \(q\), the ratio \(t/u\) is an
invariant unit near \(R\). Off \(R\) the function \(t\) itself is
a unit. Thus \(t\) generates the anti-invariant summand of
\(q_*\OO_{\widetilde Y}\) everywhere and identifies the double cover
with
\[
                \widetilde Y\simeq
                   \Spec_Y\bigl(\OO_Y[t]/(t^2-g)\bigr).
\]
By density, \eqref{eq:key} gives \(\widetilde p^*t=aD\) on all of
\(\widetilde X_0\). On the quotient we obtain \(p^*g=bD^2\).
As \(D\) is a unit on \(X_0\), this proves \(p^*H=B_0\) as Cartier
divisors. The base change of \(q\) has equation \(t^2=bD^2\).
The substitutions \(t=aD\) and \(a=t/D\) are inverse isomorphisms
of double covers, proving \eqref{eq:pullback}.
\end{proof}

\begin{remark}[The two root stacks]\label{rem:root}
The substitution \(t=aD\) in the proof identifies \(a\mapsto-a\)
with \(t\mapsto-t\).
Consequently \eqref{eq:pullback} gives a Cartesian square
\[
\begin{tikzcd}[column sep=3.5em,row sep=1.4em]
  {\sqrt[2]{(X_0,B_0)}}\arrow[r]\arrow[d] &
  {\sqrt[2]{(Y,H)}}\arrow[d]\\
  X_0\arrow[r,"p"'] &Y .
\end{tikzcd}
\]
The stabilizers on the two root stacks along the indicated divisors
are \(\mu_2\). An isomorphism on stabilizers alone would not determine
the contact order. For example, if \(m\) is a positive odd integer,
the map \(a\mapsto u=a^m\) commutes with negation. On the quotient
lines with coordinates \(b=a^2\) and \(u^2\) it induces \(u^2=b^m\).
In our case \(D\) is a unit, so \(t^2=bD^2\) vanishes to order one
along \(B_0\).
\end{remark}

\begin{remark}[Klein's formula]\label{rem:klein}
The product \(\chi_{18}\) of the \(36\)
even theta constants has weight \(18\) \cite[\S1.1, pp.~325--326]{LRZ}.
At a point \((J,\lambda,\eta)\) of \(Y\), use its ordered basis
\(\eta=(\eta_0,\eta_1,\eta_2)\) to write \(\chi_{18}=f(\eta_0\wedge\eta_1\wedge\eta_2)^{\otimes18}\).
Klein's formula \cite[\S2.1 and Th.~2.2.3]{LRZ} gives
\(f(j([N]))=\kappa\,\Delta(N)^2\) for \(\kappa\in\C^\times\).
Hence \(f=\kappa g\) on \(Y\) by density. The order of vanishing
in \eqref{eq:contact} was obtained directly from the family.
\end{remark}

\Needspace{13\baselineskip}
\subsection{The first meridian}
Lemma~\ref{lem:open} identifies \(X_0\setminus B_0\) with
\((Y\setminus H)\times\Gm\) via \(\Phi=(p,D)\). We now show that
\(\Phi\) still induces an isomorphism on fundamental groups when
we restore \(B_0\) in the source and \(H\times\Gm\) in the target.
By Section~\ref{sec:meridians}, each inclusion imposes a single
meridian relation. We use \(p^*g=bD^2\) from
Proposition~\ref{lem:contact} to check that \(\Phi\) takes a
positive meridian of \(B_0\) to a positive meridian of
\(H\times\Gm\).

\begin{proposition}\label{prop:aff}
The morphism \(\Phi=(p,D)\) induces an isomorphism
\[
           \pi_1(X_0)\iso\pi_1(Y)\times\Z\simeq\Lambda\times\Z .
\]
The second coordinate of the image of a loop \(\gamma\) is the
winding number of \(D\circ\gamma\) about zero.
\end{proposition}
\begin{proof}
Take a small disk in the \(b\)-line through \((0,P_*)\), keeping
\(P_*\) fixed. Write \(\mu_{B_0}\) for its positive boundary and
\(\mu_H\) for a positive meridian of \(H\). Since \(g\) cuts out
\(H\) and \(g(p(b,P_*))=bD(b,P_*)^2\), the first coordinate of
\(\Phi\) sends \(\mu_{B_0}\) to \(\mu_H\) up to conjugacy. The second
has winding zero because \(D\) is a unit on the disk.

Consider the induced commutative square
\[
\begin{tikzcd}[column sep=3.8em,row sep=1.5em]
 \pi_1(X_0^\circ) \arrow[r,"\sim"] \arrow[d,two heads] &
 \pi_1(Y^\circ)\times\Z \arrow[d,two heads]\\
 \pi_1(X_0) \arrow[r,"\Phi_*"'] & \pi_1(Y)\times\Z .
\end{tikzcd}
\]
\Needspace{5\baselineskip}
The upper arrow is induced by the isomorphism of Lemma~\ref{lem:open}.
Since \(B_0\) and \(H\times\Gm\) are smooth and irreducible,
Section~\ref{sec:meridians} identifies the kernels of the vertical
maps with \(\nc{\mu_{B_0}}\) and \(\nc{(\mu_H,0)}\),
respectively. The disk calculation identifies the two normal
closures. Hence the lower arrow is an isomorphism. Lemma~\ref{lem:Y}
identifies the first factor with \(\Lambda\).
\end{proof}

\subsection{The stabilizer and the meridian}\label{sec:inertia}

There are two ways to extend \(Y^\circ\) across the hyperelliptic
divisor. The root stack \(\mathcal Y=[\widetilde Y/\mu_2]\)
retains the stabilizer \(\mu_2=\{1,-1\}\) along \(H\). Its coarse space \(Y\)
has trivial stabilizers. We describe the two relations on
\(\pi_1(Y^\circ)\) and explain which one occurs in
Proposition~\ref{prop:aff}.

\begin{proposition}\label{rem:inertia}
Let \(\mu_H\) be a positive meridian of \(H\). The inclusions
\(Y^\circ\hookrightarrow\mathcal Y\) and \(Y^\circ\hookrightarrow Y\)
induce
\begin{equation}\label{eq:orb}
 \pi_1^{\rm orb}(\mathcal Y)
   \simeq \pi_1(Y^\circ)/\nc{\mu_H^2},
 \qquad
 \pi_1(Y)\simeq \pi_1(Y^\circ)/\nc{\mu_H}.
\end{equation}
The successive images of \(\mu_H\) in \(\pi_1(Y^\circ)\),
\(\pi_1^{\rm orb}(\mathcal Y)\) and \(\pi_1(Y)\) have orders
\(\infty,2,1\), respectively.
\end{proposition}
\begin{proof}
The coordinate \(t\) of Proposition~\ref{lem:contact} satisfies
\(t^2=g\), where \(g\) is a reduced local equation for \(H\).
On a transverse disk the loop \(g=\epsilon e^{2\pi i r}\),
\(0\le r\le1\), lifts to \(t=\sqrt{\epsilon}\,e^{\pi i r}\).
The involution \(\iota\), given by \(t\mapsto-t\), exchanges
the endpoints of this lift. A second turn closes
the lifted path and gives one meridian of \(R\).

Choose a contractible space \(E\mu_2\) with a free \(\mu_2\)-action
and put \(B\mu_2=E\mu_2/\mu_2\). We define
\(\pi_1^{\rm orb}(\mathcal Y)\) to be the fundamental group of
the homotopy quotient
\((E\mu_2\times\widetilde Y^{\an})/\mu_2\), where \(-1\) acts
on \(\widetilde Y\) by \(\iota\). Projection to \(B\mu_2\) is a
fibration with connected fiber \(\widetilde Y^{\an}\), and
\(\pi_2(B\mu_2)=0\). Over \(\widetilde Y\setminus R\) the action
is free, so the corresponding homotopy quotient is homotopy
equivalent to \(Y^\circ\). The inclusion \(\widetilde Y\setminus R\hookrightarrow\widetilde Y\)
therefore gives a diagram of homotopy exact sequences.
\[
\begin{tikzcd}[column sep=1.45em,row sep=1.5em]
 1\arrow[r]&\pi_1(\widetilde Y\setminus R)\arrow[r]\arrow[d,two heads]
    &\pi_1(Y^\circ)\arrow[r]\arrow[d]&\mu_2\arrow[r]\arrow[d,equal]&1\\
 1\arrow[r]&\pi_1(\widetilde Y)\arrow[r]
    &\pi_1^{\rm orb}(\mathcal Y)\arrow[r]&\mu_2\arrow[r]&1
\end{tikzcd}
\]
By Section~\ref{sec:meridians}, the left vertical map is surjective
and its kernel is normally generated by a meridian of \(R\).
Exactness shows that the middle vertical map is also surjective
and that its kernel is the image of the kernel on the left.
A meridian of \(R\) maps to \(\mu_H^2\). Since the image of the
left kernel is normal in \(\pi_1(Y^\circ)\), it equals
\(\nc{\mu_H^2}\).

The projection \(\pi_1^{\rm orb}(\mathcal Y)\to\mu_2\) sends
the class of \(\mu_H\) to \(-1\), since one turn exchanges the two
sheets of \(q\). In \(Y\) the transverse disk fills in, so
Section~\ref{sec:meridians} gives \(\pi_1(Y)=\pi_1(Y^\circ)/\nc{\mu_H}\).
Finally \(g:Y^\circ\to\Gm\) sends \(\mu_H\) to \(1\in\Z\), proving
that \(\mu_H\) has infinite order in \(\pi_1(Y^\circ)\).
\end{proof}

\begin{remark}[Algebraic inertia]\label{rem:kummer}
Fix \(P=P_*\) and consider the map from the \(b\)-line to the
affine line with coordinate \(g\) given by \(g=bD(b,P_*)^2\).
Take the strict henselizations of both lines at zero. Their
punctured spectra have tame inertia \(\widehat{\Z}(1)\)
\cite[Tags~0BUB, 0EXT and 0EYG]{Stacks}. On the second line the Kummer
cover \(z^n=g\) pulls back to \(z^n=bD(b,P_*)^2\). The unit
\(D(b,P_*)^2\) has an \(n\)-th root in the strictly henselian
source ring. Division by such a root identifies the pullback
\(\mu_n\)-equivariantly with \(z^n=b\). This gives the identity
on each tame quotient. For \(n=2\), one turn around \(b=0\)
interchanges the two square roots of \(g\). This is the action of
\(-1\in\mu_2\) on the coordinate \(t\) in \(t^2=g\).

The same sign change would occur for any odd contact order \(m\).
If \(m>1\), however, a meridian of \(B_0\) would map to \(\mu_H^m\)
under \(p\). The winding number of \(g\) modulo \(m\) would still
detect \(\mu_H\) in \(\pi_1(Y^\circ)/\nc{\mu_H^m}\).
The identity \(p^*g=bD^2\) gives \(m=1\), as required in
Proposition~\ref{prop:aff}.
\end{remark}

\Needspace{10\baselineskip}
\section{The projective complement and the second meridian}\label{sec:proj}

We embed the parameter space \(\A^1\times W\) in
\(\PP(\C^2\oplus W)=\PP^{16}\) by \((b,P)\mapsto[1:b:P]\).
Write \([s:b:P]\) for the homogeneous coordinates. Since \(D\)
has total degree \(40\) and \(\Delta\) is homogeneous of degree
\(27\), the homogenization of \(D\) is
\begin{equation}\label{eq:hom}
 D^{\mathrm h}(s,b,P)=s^{40}D(b/s,P/s)
                  =\frac{\Delta(s^2Q^2+bP)}{b^{14}} .
\end{equation}
Indeed, \(Q^2+(b/s)(P/s)=s^{-2}(s^2Q^2+bP)\), so the powers of
\(s\) cancel since \(40+14=2\cdot27\). The quotient on the right
therefore extends to a polynomial even at \(b=0\).
At \(s=0\) we obtain \(D^{\mathrm h}(0,b,P)=b^{13}\Delta(P)\).
Thus \(s\nmid D^{\mathrm h}\), and the irreducibility of \(D\)
from Lemma~\ref{lem:disc} implies that of \(D^{\mathrm h}\).

Let \(U\) be the projective complement and \(E\) its divisor at
infinity, so that
\[
       U=\PP^{16}\setminus V(D^{\mathrm h}),\qquad E=U\cap V(s).
\]
On \(s\ne0\), the map \([s:b:P]\mapsto(b/s,P/s)\) identifies
\(U\setminus E\) with \(X_0\). Every point of \(E\) has \(b\ne0\).
In the chart \(b=1\) we have \(E=\{[0:1:P]\mid\Delta(P)\ne0\}\),
so \(E\) is isomorphic to the space \(A\) of smooth quartic
equations. It is therefore smooth and irreducible. To pass from
\(\pi_1(X_0)\) to \(\pi_1(U)\), it remains to compute a meridian
of \(E\) in the coordinates of Proposition~\ref{prop:aff}.

\subsection{The sign of a frame change}
We choose the generator \(k\) in \eqref{eq:extension} so that a loop
of unitary frames over a fixed marked threefold with determinant
winding number one represents \(k\) under Lemma~\ref{lem:Y}.
Write a frame as a column \(\eta=(\eta_0,\eta_1,\eta_2)^{\mathsf T}\).
A matrix \(M\in\GL_3(\C)\) acts on \(Y\) by sending
\((J,\lambda,\eta)\) to \((J,\lambda,M\eta)\). Since inversion on
\(J\) identifies \(\eta\) and \(-\eta\), this action factors through
\(\GL_3/\mu_2\), where \(\mu_2=\{I,-I\}\).
To measure the winding of a loop of frame changes modulo sign, use
the character
\[
    \GL_3/\mu_2\longrightarrow\Gm,\qquad
                         [M]\longmapsto(\det M)^2.
\]
The kernel is isomorphic to \(\mathrm{SL}_3\), since a class with
squared determinant one has a unique representative of determinant one.
As \(\mathrm{SL}_3(\C)\) is connected and simply connected, the
character identifies \(\pi_1(\GL_3/\mu_2)\) with \(\Z\).

Fix \(y_0\in Y\) and let \(\zeta\in\pi_1(Y)\simeq\Lambda\) be the
image under the orbit map \([M]\mapsto[M]\cdot y_0\) of the generator
on which \((\det M)^2\) winds once counterclockwise. This element is
central. Indeed, the action map \((\GL_3/\mu_2)\times Y\to Y\)
induces the identity on the second factor of the fundamental group,
and the images of the two factors commute.

To represent \(\zeta\), let the following path act on \(y_0\).
\[
       M(r)=\diag(e^{\pi i r},e^{\pi i r},e^{-\pi i r}),
                  \qquad 0\le r\le1 .
\]
The path joins \(I_3\) to \(-I_3\) and \((\det M(r))^2=e^{2\pi i r}\),
so its image in \(\GL_3/\mu_2\) represents the chosen generator.
Keep a marking above \(y_0\) fixed along the path. Inversion identifies
the final frame with the initial frame and changes the marking by
\(-I_6\), so \(\rho(\zeta)=-I_6\). Two turns in \(\GL_3/\mu_2\)
lift to \(M(r)\) followed by \(-M(r)\) in \(\GL_3\). The determinant
of this loop winds once, so \(\zeta^2=k\).

\Needspace{11\baselineskip}
\begin{proposition}\label{prop:infinity}
In the coordinates of Proposition~\ref{prop:aff} a positive meridian
of \(E\) is \((\zeta^9,-40)\). In particular
\begin{equation}\label{eq:group}
     \pi_1(U)\simeq
       (\Lambda\times\Z)/\langle(\zeta^9,-40)\rangle
\end{equation}
and there is an exact sequence
\begin{equation}\label{eq:index}
  1\longrightarrow\Lambda\longrightarrow\pi_1(U)
        \longrightarrow\Z/40\Z\longrightarrow1 .
\end{equation}
\end{proposition}
\begin{proof}
Fix a smooth quartic \(P_\infty\), for example
\(x_0^4+x_1^4+x_2^4\). Take the transverse disk
\(s\mapsto[s:1:P_\infty]\) and shrink it so that
\(F_s=P_\infty+s^2Q^2\) is smooth throughout. On its punctured
part the affine coordinates are \((s^{-1},s^{-1}P_\infty)\).
By \eqref{eq:hom}, the second coordinate of \(\Phi\) satisfies
\begin{equation}\label{eq:winding}
   D(s^{-1},s^{-1}P_\infty)=s^{-40}\Delta(F_s).
\end{equation}
Since \(\Delta(F_s)\) is a unit on the disk, the winding is \(-40\).

For the first coordinate, write \(s=v^2\) and choose \(a=v^{-1}\).
Then \(Q^2+s^{-2}P_\infty=s^{-2}F_s\), so \eqref{eq:N} gives
\(N=v^{-3}F_s\). The corresponding frame is \(v^3\eta(F_s)\).
Let \(y(s)\in Y\) be the Jacobian of \(C_{F_s}\) with frame
\(\eta(F_s)\). Then the first coordinate of \(\Phi\) is
\([v^3 I_3]\cdot y(s)\). Since \(y(s)\) extends across \(s=0\),
its boundary loop is null-homotopic. Only the loop \([v^3 I_3]\)
in \(\GL_3/\mu_2\) contributes to the meridian. Its squared
determinant is \(v^{18}=s^9\), so the first coordinate is \(\zeta^9\).

Since \(\zeta\) is central, the meridian \((\zeta^9,-40)\) is
central in \(\Lambda\times\Z\). Section~\ref{sec:meridians} now
gives \eqref{eq:group}.
No nonzero power of \((\zeta^9,-40)\) belongs to
\(\Lambda\times\{0\}\), so the first factor embeds in the quotient.
Its image is the kernel of reduction of the second coordinate
modulo \(40\), proving \eqref{eq:index}.
\end{proof}

\subsection{The cyclic cover}
We realize the subgroup \(\Lambda\subset\pi_1(U)\) in
\eqref{eq:index} by a cyclic cover. In the affine space
\(\A^2_{\C}\times W\simeq\A^{17}_{\C}\) define the hypersurface
\[
   S_D=\{(s,b,P)\in\A^2_{\C}\times W\mid D^{\mathrm h}(s,b,P)=1\}.
\]
Projection from the origin gives a map
\begin{equation}\label{eq:cover}
    S_D\longrightarrow U,\qquad (s,b,P)\longmapsto[s:b:P].
\end{equation}
This map is a \(\mu_{40}\)-torsor. Indeed, choose a representative
\((s,b,P)\in\C^2\times W\) of a point \([s:b:P]\in U\).
The lifts of this point are the triples \((rs,rb,rP)\) with
\(r^{40}=D^{\mathrm h}(s,b,P)^{-1}\). This equation defines a finite
\'etale cover on each projective chart. On \(s=1\), the coordinate
\(r\) satisfies \(r^{40}=D(b,P)^{-1}\). A loop along which \(D\)
winds \(n\) times therefore multiplies \(r\) by
\(\exp(-2\pi i n/40)\). By Proposition~\ref{prop:aff}, the
monodromy character on this chart is
\[
         (\lambda,n)\longmapsto\exp(-2\pi i n/40)
           \qquad\text{on }\pi_1(X_0)=\Lambda\times\Z .
\]
This character is surjective and kills \((\zeta^9,-40)\).
Consequently \eqref{eq:cover} is connected and has fundamental
group the copy of \(\Lambda\) in \eqref{eq:index}.

\Needspace{14\baselineskip}
\section{The plane curve}\label{sec:plane}

We have computed the fundamental group of the complement
\(U=\PP^{16}\setminus V(D^{\mathrm h})\). To obtain a plane curve
with the same complement group, we intersect \(V(D^{\mathrm h})\)
with a general plane \(\Pi\). The Lefschetz theorem for complements
allows us to recover \(\pi_1(U)\) from \(U\cap\Pi\). We will see
that the equation of this plane section is precisely \(F_C=0\)
and that the cyclic cover \eqref{eq:cover} restricts to the cover
in Theorem~\ref{thm}.

\begin{proof}[Proof of Theorem~\ref{thm}]
For a reduced hypersurface \(Z\subset\PP^{16}\), inclusion of a
general plane complement induces an isomorphism
\begin{equation}\label{eq:section}
 \pi_1\bigl(\Pi\setminus(\Pi\cap Z)\bigr)
              \iso\pi_1(\PP^{16}\setminus Z).
\end{equation}
Indeed, apply the Zariski hyperplane section theorem in the form
of \cite[\S2, Main Theorem and Cor.~2.1]{Shimada} to the linear
embedding \(\PP^2\hookrightarrow\PP^{16}\) moved by a general
projective automorphism. Its image has dimension two and
\(\pi_1(\PP^2)=1\). The cokernel of the induced map
\(\pi_2(\PP^2)\to\pi_2(\PP^{16})\) vanishes, since a line generates
both groups. This gives \eqref{eq:section} without a smoothness
assumption on \(Z\). For a fixed plane \(\Pi_0\), the orbit map
\(\mathrm{PGL}_{17}\to\operatorname{Gr}(3,\C^2\oplus W)\),
\(h\mapsto h\Pi_0\), is smooth and open, so the conclusion holds on a nonempty Zariski
open set of planes.

Take \(Z=V(D^{\mathrm h})\). By Bertini's theorem
\cite[Th.~1.1(A)]{FL} the general plane section is irreducible.
Indeed the plane has codimension \(14<15=\dim Z\). A general
plane meets the singular locus of \(Z\) in at most finitely many
points and is transverse on the smooth locus. The section is
therefore generically reduced and, as a plane hypersurface,
integral. Its degree is \(40\) by \eqref{eq:hom}.

On a general plane the restrictions of \(s,b\) are independent.
Complete them to coordinates \(s,b,w\) on that plane. Its inclusion
then takes the form
\[
          [s:b:w]\longmapsto[s:b:sP_0+bP_1+wP_2].
\]
Conversely every plane on which \(s,b\) are independent admits
such a parametrization. The open conditions on planes thus pull back
to a nonempty Zariski open of \(W^3\), with \(P_2\ne0\).
Substitution in \eqref{eq:hom} gives \eqref{eq:curve}. Since
\(\Q^{45}\) is Zariski dense in \(\C^{45}\), a rational triple
exists. The resultant defining \(\Delta\) has integral coefficients,
so for this triple \(F_C\) has rational coefficients. Since
\(C_{\C}\) is integral, the resulting curve over \(\Q\) is
geometrically integral.

The linear inclusion of affine spaces underlying the plane
parametrization is
\[
 \A^3_{\C}\longrightarrow\A^2_{\C}\times W,\qquad
 (s,b,w)\longmapsto(s,b,sP_0+bP_1+wP_2).
\]
It pulls \(D^{\mathrm h}\) back to \(F_C\), so the inverse image
of \(S_D\) is precisely the surface \(S_C\subset\A^3_{\C}\)
defined in the introduction. Thus the restriction of
\eqref{eq:cover} to \(X=U\cap\Pi\) is \(S_C\to X\).
By \eqref{eq:section}, inclusion identifies \(\pi_1(X)\) with
\(\pi_1(U)\). The restricted monodromy character is therefore
surjective with kernel \(\Lambda\). In particular, \(S_C\) is
connected and \(\pi_1(S_C)\simeq\Lambda\) has index \(40\)
in \(\pi_1(X)\).
\end{proof}

\Needspace{9\baselineskip}
\begin{proof}[Proof of Corollary~\ref{cor:kernel}]
By Theorem~\ref{thm}, the cover \(S_C\to X\) identifies
\(\Lambda\) with a subgroup of index \(40\) in \(\pi_1(X)\).
Thus \(R(\pi_1(X))=R(\Lambda)\) by Section~\ref{sec:group}.
The Riemann existence theorem \cite[Exp.~XII, Cor.~5.2]{SGA}
and Deligne's theorem (Theorem~\ref{thm:deligne}) now give
\[
 \ker\bigl(\pi_1(X)\to\pi_1^{\et}(X)\bigr)
 =R(\pi_1(X))=R(\Lambda)=\langle k^2\rangle .
\]
Since \(k\) has infinite order, this kernel is infinite cyclic.
In particular, \(\pi_1(X)\) is not residually finite.
\end{proof}

\enlargethispage{1.25\baselineskip}
\begin{remark}\label{rem:centrality}
The kernel in Corollary~\ref{cor:kernel} is also central in
\(\pi_1(X)\). Indeed, by \eqref{eq:section} and \eqref{eq:group}
we have
\[
       \pi_1(X)\simeq
       (\Lambda\times\Z)/\langle(\zeta^9,-40)\rangle .
\]
Under this isomorphism, the generator \(k^2\) of the kernel
corresponds to the class of \((k^2,0)\). Since \(k\) is central in
\(\Lambda\), the element \((k^2,0)\) commutes with every element
of \(\Lambda\times\Z\), and its class is central in the quotient.
\end{remark}

\begin{remark}[A loop in the kernel]\label{rem:loop}
Fix a smooth quartic equation \(N\in A\). For \(z\in\Gm\), put
\(M(z)=\diag(z,1,1)\) and \(N_z(x)=zN(M(z)^{-1}x)\).
Define \(f:\Gm\to X_0^\circ\subset U\) by
\(f(z)=\Phi^{-1}([N_z],\Delta(N))\) using \eqref{eq:inverse}. By \eqref{eq:res}, \(M(z)\)
pulls the residue frame of \(C_{N_z}\) back to \(M(z)\eta(N)\),
since \(\det M(z)=z\) cancels the factor \(z\) in \(N_z\).
One positive turn of \(z\) therefore gives \((k,0)\) in
\(\pi_1(X_0)\), as the determinant winds once and \(D\) stays constant.

By \eqref{eq:index}, \(k\) has infinite order in \(\pi_1(U)\).
Its image in \(\pi_1^{\et}(U)\) has order two because
\(R(\pi_1(U))=R(\Lambda)=\langle k^2\rangle\).
Now put \(h(z)=f(z^2)\). The map \(h:\Gm\to U\) sends a generator of
\(\pi_1(\Gm)\) to \(k^2\), so it induces an injection on topological
fundamental groups. Every finite \'etale cover of \(U\) pulls back
along \(h\) to a trivial cover of \(\Gm\), since \(k^2\) acts trivially
on the fiber over \(h(1)\).

The inverse of the topological isomorphism \eqref{eq:section} carries
the class of \(t\mapsto h(e^{2\pi i t})\) to a generator of the kernel
in Corollary~\ref{cor:kernel} on \(X\). The \'etale analogue of
\eqref{eq:section} cannot detect this class even on \(U\).
\end{remark}

\end{document}